\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,upquote,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\B}{\overline{\Q}}
\newcommand{\td}{\operatorname{trdeg}}
\newcommand{\acl}{\operatorname{acl}}
\newcommand{\lin}{\mathrm{lin}}
\newcommand{\alg}{\mathrm{alg}}
\newcommand{\T}{\mathcal T}
\newcommand{\ang}[1]{\langle #1\rangle}
\title{Algebraic independence over towers of exponential equations}
\author{Christopher D. Long\\[3pt]\small\href{https://orcid.org/0009-0002-7614-381X}{ORCID 0009-0002-7614-381X}}
\date{January 2, 2027}
\begin{document}
\maketitle
\begin{abstract}
Assuming Schanuel's conjecture over the complex numbers, we determine how much transcendence degree survives successive solutions of exponential equations when each step uses a bounded number of parameters. We allow the exponential arguments to depend either affinely or algebraically on the parameters. In a finite-dimensional strong rational space, the largest subspace reachable by such steps determines the intersection of its exponential graph field with the tower. We show that the same fields arise from isolated complex solutions. For explicit real systems, the strongly connected components of a directed graph determine the least bound for each coordinate. Both hierarchies are strict. For every fixed linear bound we also give an infinite algebraically independent family over the corresponding field, each member obtainable with one algebraic parameter.
\end{abstract}

\section{Introduction}
Given a system of coupled exponential equations, can one recover even a single coordinate by solving simpler equations in succession? Consider the positive solution of
\[
 e^{x_1}=5+x_2,\qquad e^{x_2}=7+x_3,\qquad e^{x_3}=11+x_1.
\]
Under Schanuel, all three numbers remain algebraically independent over a field allowing arbitrarily many successive two-parameter steps as defined below. The field includes nested Lambert \(W\) values. Yet the equations can be rewritten as one equation with nested exponentials of the unknown. The distinction between nesting inside a solve and nesting completed solves is essential.

The two bounds give different answers even for a single positive real unknown. Let \(u_n\) solve \(\sum_{j=1}^n e^{u_n^j}=n+1\). The arguments lie on a curve, but we will show that \(u_n\) requires exactly \(n\) linear parameters. In fact all \(u_n\) with \(n>k\) are jointly algebraically independent over the entire linear tower of bound \(k\).

Our starting point is the following hypothesis, abbreviated SC throughout. For every finite-dimensional rational subspace \(V\subset\C\),
\[
 \delta(V):=\td_{\Q}\Q(V,\exp V)-\dim_{\Q}V\ge0 .
\]
We use this statement alone from \cite{OpenAI}. All arithmetic theorems below assume SC. All closures \(\acl\) are ordinary field-theoretic algebraic closures inside \(\C\).

Chow \cite[Theorem 1]{Chow} discusses closed forms and states a conditional obstruction due to Lin \cite{Lin}. Cruz and Koshkin \cite{CK} use related sequences of exponentials and logarithms to study the quadratrix. Wang \cite[Theorems 1 and 2]{Wang} treats several algebraic slopes over the elementary numbers and independence of Lambert values. Cheng et al.~\cite{Cheng} prove conditional linear disjointness of separate exponential and logarithmic towers over the algebraic numbers. Broudy and Eterovi\'c \cite[Theorem 4.2]{BE} allow more general base fields. Here a single tower allows both operations, and coefficients and slopes can depend on earlier solutions. The two-dimensional obstruction in \cite[Lemma 2]{Welfare} motivated this question. We return to that application after Corollary~\ref{criterion}. The companion paper \cite{Nested} allows unrestricted exponential nesting within each solve.

The underlying predimension calculus is classical. Kirby \cite{Kirby10,Kirby13} develops exponential algebraic closure, perfectly rotund varieties, simple strong extensions and their decomposition. See especially \cite[Theorem 5.10 and Sections 7--9]{Kirby13} for related decomposition and generation questions. For strong hulls containing the kernel and for free amalgamation see also \cite[Definition 3.18, Lemma 3.19 and Section 3.4, arXiv version]{AHKK}. We work with finite-dimensional rational spaces without first adjoining the kernel. Our additional constraint measures the linear or algebraic dimension of the \emph{arguments} in each step. The point is to descend that constraint through intersection with a fixed space. This gives an exact field intersection, a formula for arbitrary tuples, and explicit hierarchies in the usual complex exponential field. Our bounds do not measure generation by iterated exponential terms within one equation.

\section{Two classes of towers}
Put \(K_V=\acl(\Q(V,\exp V))\) and write \(\dim\) for rational dimension on argument spaces. A rational basis and its exponentials suffice to generate \(K_V\) up to algebraic closure. Throughout, argument spaces are finite-dimensional over \(\Q\). Call \(V\) \emph{tight} if \(\delta(V)=0\). For \(U\subseteq V\) define
\begin{align*}
 \ell(V/U)&=\dim_{K_U}\big((K_U+\operatorname{span}_{K_U}V)/K_U\big),\\
 a(V/U)&=\td_{K_U}K_U(V).
\end{align*}
Here \(K_U\) in the quotient denotes the line of constants. Both quantities ignore exponentials of the new arguments. In particular \(a\le\ell\le\dim V-\dim U\).

\begin{definition}
Fix \(k\ge1\) and \(b=\ell\) or \(a\). A tower is a finite flag of tight spaces
\[
 0=V_0\subseteq V_1\subseteq\cdots\subseteq V_s,
 \qquad b(V_i/V_{i-1})\le k .
\]
The union of the \(K_{V_s}\) is denoted by \(\T_k^\lin\) for \(\ell\), and by \(\T_k^\alg\) for \(a\). We write \(\T\) when the choice is fixed.
\end{definition}

To interpret a step, let \(E=K_U\) and extend a basis of \(U\) by \(m\) arguments \(y\) independent modulo \(U\). Tightness of the extension is equivalent to
\(\td_E E(y,\exp y)\le m\), since SC gives the opposite bound. Equivalently the graph point satisfies algebraic equations over \(E\) cutting out a variety of dimension at most \(m\) in \(\C^m\times(\C^\times)^m\). The affine linear equations over \(E\) satisfied by \(y\) cut out a space of dimension \(\ell(V/U)\), since their relations are exactly the linear dependencies among \(1,y_1,\ldots,y_m\) over \(E\). The linear bound means the arguments lie on an affine subspace of dimension at most \(k\) over \(E\). The algebraic bound allows any algebraic locus of dimension at most \(k\). These are semantic conditions on solutions. Merely counting equations without checking dimension would be insufficient.

\begin{lemma}\label{basic}
For tight spaces \(U,V\), their sum and intersection are tight. Moreover \(K_U,K_V\) are linearly disjoint over \(K_{U\cap V}\). The two tower unions are algebraically closed fields.
\end{lemma}
\begin{proof}
The graph field of a sum is the algebraic closure of the compositum. Since \(K_{U\cap V}\subseteq K_U\cap K_V\), submodularity of transcendence degree and modularity of dimension give the usual predimension inequality \cite[Lemma 7.1]{Kirby13}
\[
 0\le\delta(U+V)+\delta(U\cap V)\le\delta(U)+\delta(V)=0 .
\]
Equality makes transcendence bases over \(K_{U\cap V}\) jointly independent. We use the standard field fact that algebraically closed subfields independent in this sense over an algebraically closed base are linearly disjoint. Indeed for any two finite tuples, one from each field, the product of their irreducible loci over the base is irreducible and has the dimension of their joint locus. The joint locus therefore equals the product, giving injectivity of the tensor product of the coordinate rings. Taking all tuples gives the fact.

Append to a tower ending at \(U\) the spaces \(U+V_i\) of any other tower. The step bounds cannot increase upon enlarging the coefficient field and adjoining the same new arguments. Thus the fields form a directed family, proving the assertion.
\end{proof}

\begin{proposition}\label{scalar}
The field \(\T_1^\lin\) is exactly the union obtained from \(\B\) by taking algebraic closures and adjoining \(w,e^{c_1w},\ldots,e^{c_mw}\) at each step, where
\[
 P(w,e^{c_1w},\ldots,e^{c_mw})=0
\]
for a nonzero polynomial over the previous field and rationally independent slopes \(c_j\) in that field, \(m\ge1\).
\end{proposition}
\begin{proof}
The scalar equation cannot be an identity. On collecting its exponential monomials we obtain distinct exponents by independence of the slopes. To isolate a term with exponent \(\lambda\), apply sufficiently high powers of \(d/dX-\mu\) for all other exponents \(\mu\). They annihilate those terms and act injectively on \(e^{\lambda X}\C[X]\).

Starting at a tight \(U\), take \(E=K_U\). If \(w\notin E\), the \(m\) arguments are independent modulo \(U\), and the polynomial cuts the relative transcendence degree down to at most \(m\). If \(w\in E\), only exponentials of a basis modulo \(U\) are needed up to algebraic closure. In both cases SC gives tightness and the linear bound holds.

Conversely take a linear step of bound one. If all new arguments are in \(E\), simply exponentiate each, using \(P=X-c\) to exponentiate \(c\) with slope one. Otherwise choose a basis modulo \(U\) and write its entries as \(y_i=b_i+c_i w\), with \(w\notin E\) and \(b_i,c_i\in E\). An invertible rational change of basis preserves the graph field up to algebraic closure. Such row operations arrange that the first \(r\) slopes are rationally independent and the others zero. Adjoin the exponentials of the last \(m-r\) entries. This intermediate space is tight by SC and the bound of one new value per entry. Over its field the tuple \(w,e^{y_1},\ldots,e^{y_r}\) has transcendence degree at most \(r\), since \(w\) is recovered from \(y_1\). Take a nonzero polynomial relation, exponentiate the offsets \(b_i\) separately, and substitute \(e^{y_i}=e^{b_i}e^{c_iw}\). The rescaling preserves nonvanishing of the polynomial. If extra coefficients have already been adjoined in the simulation, the same nonzero polynomial over the larger field still works. This constructs the required field inside the scalar tower, allowing auxiliary values.
\end{proof}

In particular both towers admit logarithms, exponentiation and Lambert inversions by \(Y-a\), \(X-a\) and \(XY-a\) at slope one, respectively, whenever the indicated solution exists.

\section{Isolated solutions give exactly the same fields}
There is an equivalent description in terms of local complex solutions. Start from \(\B\). Over the current algebraically closed field \(E\), choose an algebraic set \(X\subseteq\C^m\) over \(E\) of dimension at most \(k\), requiring an affine linear space in the linear version. Adjoin the coordinates of any isolated complex solution
\[
 y\in X,\qquad P_j(y,\exp y)=0\quad(1\le j\le s),
\]
together with its coordinatewise exponentials, and take algebraic closure. The polynomials have coefficients in \(E\). There is no bound on \(m\) or \(s\).

\begin{proposition}\label{analytic}
These operations give \(\T_k^\lin\) and \(\T_k^\alg\), respectively. It suffices to allow solutions nonsingular for a square system of graph equations in the ambient \(m\) variables. Additional equations defining \(X\) may be imposed.
\end{proposition}
\begin{proof}
Suppose \(E=K_U\) for a tight \(U\). Choose a subtuple \(t\) of \(y\) giving a rational basis of the new arguments modulo \(U\), of size \(r\). If \(r=0\) there is nothing to adjoin. Otherwise \(y=Bt+u\) for a rational matrix \(B\) and \(u\in U^m\), with the rows selecting \(t\) an identity block. Clear denominators by setting \(t=Nv\) with \(N\) a positive integer making \(NB\) integral. Substitution gives polynomial equations in \(v,\exp v\) after clearing Laurent monomials, since \(\exp u\) is over \(E\). Include the equations of \(X\). The solution remains isolated by injectivity of the affine substitution. The algebraic locus of \((v,\exp v)\) over \(E\) meets the complex exponential graph locally in an isolated point. The locus is geometrically irreducible since \(E\) is algebraically closed. The chosen point is smooth since it is generic over \(E\) in characteristic zero. Take centred local analytic coordinates on the locus. By R\"uckert's Nullstellensatz \cite[Corollary 3.9, author version]{AS}, a power of each coordinate belongs to the ideal of the \(r\) graph equations. This also holds in the formal power series ring in the local coordinates. Hence its dimension, equal to the dimension of the locus, is at most \(r\) by \cite[Proposition 10.60.9]{Stacks}. SC gives the reverse bound. Hence \(U+\ang{y}_{\Q}\) is tight, and \(X\) supplies the required parameter bound. Its graph field is exactly \(\acl(E(y,\exp y))\), so this argument iterates starting at \(U=0\).

Conversely, take a tight step with new basis \(y\) of length \(m\) modulo \(U\). Take \(X\) to be its affine linear or algebraic locus as appropriate. Consider every polynomial relation \(P\) over \(E\) of \((y,\exp y)\). We claim the rows
\[
 \big(P_{X_i}(y,\exp y)+e^{y_i}P_{Y_i}(y,\exp y)\big)_{i=1}^m
\]
span dimension \(m\). Otherwise a nonzero common null vector over \(F=E(y,\exp y)\) defines an \(E\)-derivation \(\partial\) of \(F\), prescribing its entries as \(\partial y_i\) and setting \(\partial e^{y_i}=e^{y_i}\partial y_i\). Annihilating all relations is precisely what makes the prescription well defined.

Let \(C_0=\ker\partial\), and change the argument basis by an integral unimodular matrix so that \(m-r\) entries are constants and the remaining \(r>0\) are rationally independent modulo \(C_0\). This is possible because the integer relations modulo \(C_0\) form a saturated subgroup. The transformed exponentials are the corresponding monomials, so the differential equations persist. The constant arguments and their exponentials lie in \(C_0\) and contribute at least \(m-r\) to \(\td_E C_0\) by SC applied together with \(U\). Ax's differential theorem \cite[Theorem 3]{Ax}, as stated in \cite[Theorem 5.1, arXiv version]{Kirby10}, gives \(\td_{C_0}F\ge r+1\) from the other pairs. This contradicts \(\td_E F=m\). Choosing \(m\) independent rows now gives the desired nonsingular equations and isolation by the inverse function theorem.
\end{proof}

Thus, for example, an isolated simultaneous solve in \(k\) variables with exponentials of any finite list of polynomials in those variables lies within the algebraic bound. Include the variables themselves among the arguments and use the graph of the polynomial list as \(X\). The analogous assertion for affine linear lists holds with the linear bound.

\section{The intersection theorem}
Call a finite-dimensional rational space \(H\) \emph{strong} if \(\delta(D)\ge\delta(H)\) for every finite-dimensional \(D\supseteq H\). Every tight space is strong. Every finite tuple is contained in a finite-dimensional strong space, by minimizing the nonnegative integer \(\delta\) among spaces containing the tuple.

\begin{theorem}\label{main}
Fix either bound \(b\) and \(k\). In every finite-dimensional strong \(H\) there is a largest subspace \(R\) reachable from zero by an allowed flag inside \(H\). Then
\begin{align}
 K_H\cap\T&=K_R,\qquad K_H\text{ and }\T\text{ are linearly disjoint over } K_R,\label{eq:ld}\\
 \td_{\T}\T(u)&=\td_{K_R}K_R(u)\qquad (u\text{ any finite tuple in }K_H),\label{eq:tuple}\\
 \td_{\T}\T K_H&=\dim H+\delta(H)-\dim R.\label{eq:td}
\end{align}
The formula leaves the finite-dimensional subspace problem of finding \(R\). It does not presume an algorithm for testing all rational subspaces.
\end{theorem}
\begin{proof}
For a tight \(V\), submodularity gives
\[
 \delta(H)\le\delta(H+V)\le\delta(H)-\delta(H\cap V)\le\delta(H).
\]
Thus \(H\cap V\) is tight, and the field argument of Lemma~\ref{basic} gives linear disjointness of \(K_H,K_V\) over \(K_{H\cap V}\).

Intersect any external flag \(V_i\) with \(H\), writing \(U_i=H\cap V_i\). For a basis of \(U_i\), both its affine linear rank and its transcendence degree over \(K_{U_{i-1}}\) are unchanged upon extending coefficients to \(K_{V_{i-1}}\). For linear rank use linear disjointness on the basis entries together with \(1\). For transcendence degree use it on monomials. Hence
\[
 b(U_i/U_{i-1})\le b(V_i/V_{i-1}) .
\]
This proves descent of the entire flag, including steps with new coefficients coming from outside \(H\).

Internal reachable spaces are closed under sum by Lemma~\ref{basic}. A reachable space of maximum dimension is therefore the unique largest one, \(R\). For each external tower append an internal flag reaching \(R\) by taking sums. The enlarged final space \(V\) satisfies \(V\cap H=R\), by descent and maximality. The disjointness proved above holds over \(K_R\) for this cofinal family. Every finite linear relation occurs at a finite stage. This proves \eqref{eq:ld}, and independence of monomials gives \eqref{eq:tuple}. Subtracting \(\td_\Q K_R=\dim R\) gives \eqref{eq:td}.
\end{proof}

\begin{corollary}\label{criterion}
Let \(H\) be strong as in Theorem~\ref{main}. The full transcendence degree of \(K_H\) over \(\Q\) survives over \(\T\) precisely when every nonzero tight \(U\subseteq H\) has \(b(U/0)>k\). If \(H\) has a rational basis \(z_1,\ldots,z_n\) algebraically independent over \(\Q\), this says that for every integer matrix \(M\) of row rank \(r\) with \(1\le r\le k\) and \(n\) columns,
\[
 \td_\Q\Q(Mz,\exp(Mz))>r .
\]
Under this basis hypothesis, for \(k=1\) it suffices and is necessary that every nonzero integral combination \(s\) of the \(z_i\) be algebraically independent of \(e^s\).
\end{corollary}
\begin{proof}
A nontrivial flag has a first nonzero step, and any such step is itself a flag. For the second assertion every rationally independent tuple in \(H\) is algebraically independent, by completing its coefficient rows to a rational basis. Both initial bounds then equal the row rank. Clear denominators to obtain the matrix test.
\end{proof}

\paragraph{The two-unit welfare constant.}
In the notation of \cite[Sections 3 and 4]{Welfare}, write \(\kappa\) for the quantity denoted there by \(k\), and put \(H=\ang{I,2i\kappa I}_{\Q}\) with \(i^2=-1\). We use the following facts established there under SC. The field \(K=\acl(\Q(t,p,d))\) has transcendence degree two and contains the two generators and their exponentials. The generators are algebraically independent, and every nonzero integral combination is algebraically independent of its exponential. Thus \(H\) is tight and \(K=K_H\), since the two algebraically closed fields are nested and have equal finite transcendence degree. Corollary~\ref{criterion} and \eqref{eq:tuple} show that every pair among
\[
 t,\ p,\ \beta,\ C,\ I,\ \kappa I,\ U,\ W
\]
remains algebraically independent over \(\T_1^\alg\), since each pair is independent over \(\Q\) by \cite[Theorem 1]{Welfare}. In particular the family minimum \(\beta\) is transcendental over this larger field. Since \(K_H\subseteq\T_2^\lin\), its least positive bound in either hierarchy is two. This conclusion concerns the family minimum regardless of global optimality. It leaves open membership in the unrestricted one-unknown field of \cite{Nested}.

\section{The least bound for a tuple}
The internal test also yields an invariant of a finite tuple. Write \(U\prec V\) for an inclusion of tight spaces with no tight space strictly in between. A saturated flag consists of such steps. The following is the modular lattice Jordan--H\"older argument \cite{GN} with two numerical labels. We include the proof to check that the labels are preserved.

\begin{proposition}\label{width}
Let \(D\) be tight. Every saturated flag from \(0\) to \(D\) has the same multiset of pairs
\[
 \big(\ell(V/U),a(V/U)\big),\qquad U\prec V .
\]
For either choice of \(b\), \(D\) is reachable exactly when every corresponding entry in this multiset is at most \(k\).
\end{proposition}
\begin{proof}
For tight \(P,Q\), the intervals from \(P\cap Q\) to \(P\) and from \(Q\) to \(P+Q\) correspond by sum with \(Q\) and intersection with \(P\). These operations preserve tightness, and are inverses by the modular law for vector spaces. Their endpoint bounds agree since the arguments contributed by \(P\) have the same ranks over \(K_Q\) as over \(K_{P\cap Q}\), by Lemma~\ref{basic}.

Induct on dimension. For two different penultimate spaces \(P,Q\) of saturated flags to \(D\), their sum is \(D\). The preceding correspondence makes \(P\cap Q\) a predecessor of each, with the last two labels exchanged along the two routes from \(P\cap Q\) to \(D\). Apply induction below \(P\) and \(Q\), using a common flag to \(P\cap Q\). Equal penultimate spaces require only induction. Finally inserting tight intermediate spaces cannot increase either bound on either new step. Any flag can be saturated by finitely many insertions.
\end{proof}

If a tuple \(u\) belongs to some \(K_D\) with \(D\) tight, there is a unique smallest such \(D(u)\). Indeed choose minimal dimension and apply the intersection statement of Lemma~\ref{basic}. Then \(u\in\T\) if and only if \(D(u)\) is reachable, by Theorem~\ref{main} with \(H=D(u)\). Let \(w_b(u)\) denote the largest relevant entry in Proposition~\ref{width}, taking the empty maximum to be zero. The least \emph{positive} bound is \(\max(1,w_b(u))\). Zero cost can occur even for a transcendental output. For instance \(D(e)=\Q\cdot 1\), since this line is tight, its graph field contains \(e\), and \(e\) is transcendental by SC. Both labels vanish on this step. If no such \(D\) exists, no tower contains the tuple. This argument concerns a field containing \(u\), which need not have \(u\) itself among its chosen arguments.

\section{Explicit systems from directed graphs}
Let \(G\) have vertices \(1,\ldots,n\) and a nonempty set \(S_i\) of out-neighbours at each vertex. Loops are allowed. Take pairwise distinct primes \(p_i>|S_i|\) and consider
\begin{equation}\label{graph}
 e^{x_i}=L_i(x),\qquad L_i(X)=\prod_{j\in S_i}(p_i+X_j) .
\end{equation}
Write \(C(i)\) for the strongly connected component of \(i\). Define
\[
 d_i=\max_{j\text{ reachable from }i}|C(j)|,\qquad
 J_k=\{i:d_i\le k\},
\]
including paths of length zero.

\begin{theorem}\label{examples}
System \eqref{graph} has a unique solution in the nonnegative orthant, and it is positive. Its coordinates are algebraically independent over \(\Q\). For either tower of bound \(k\), the coordinates in \(J_k\) belong to the tower and all remaining coordinates are jointly algebraically independent over it. In particular
\[
 \td_{\T}\T(x_1,\ldots,x_n)=n-|J_k|.
\]
Each \(d_i\) is the least positive bound needed to obtain \(x_i\).
\end{theorem}
\begin{proof}
The map \(x\mapsto(\log L_i(x))_i\) maps the closed orthant into itself with sup norm Lipschitz constant at most \(\max_i |S_i|/p_i<1\). This proves the analytic assertion.

Let \(D=\ang{x_1,\ldots,x_n}_{\Q}\) have dimension \(r\). Each exponential belongs to \(\Q(x)\), so SC and the rational linear relations give \(\td_\Q\Q(x)=r\). Consequently \(x\) is generic over \(\Q\) on the rational linear subspace defined by all its homogeneous rational linear relations. If an integral row \(m\) gives such a relation, then
\[
 \prod_{m_i>0}L_i(x)^{m_i}=\prod_{m_i<0}L_i(x)^{-m_i}.
\]
The polynomial identity holds throughout that subspace, hence at zero. At zero the factors are \(p_i^{|S_i|}\), so unique factorization gives \(m=0\). Thus \(r=n\), the coordinates are algebraically independent and \(D\) is tight.

We classify all tight subspaces of \(D\). Represent one by the row space \(P\subseteq\Q^n\) of an integer matrix \(M\) of full row rank. For every \(m\in P\cap\mathbb Z^n\), tightness implies
\[
 \prod_i L_i(X)^{m_i}\quad\text{is algebraic over }\Q(MX)
 \quad\text{in }\Q(X_1,\ldots,X_n),
\]
by algebraic independence of \(x\). Every directional derivation along \(v\in\ker_{\Q} M\) therefore annihilates this product. Logarithmic differentiation gives
\[
 \sum_i m_i\sum_{j\in S_i}\frac{v_j}{p_i+X_j}=0 .
\]
The factors \(p_i+X_j\) indexed by the edges are pairwise nonassociate primes. Clearing denominators and reducing modulo each such factor gives \(m_iv_j=0\) on every edge. Let \(J\) be the union of the row supports of \(P\). Thus \(P\) contains the coordinate row for every successor of a vertex in \(J\), and \(J\) is closed under successors. Conversely these coordinate row inclusions suffice for tightness, since every relevant product then belongs to \(\Q(MX)\). In particular any successor-closed set gives a tight coordinate space.

Consider a flag inside \(D\). Because the \(x_i\) are algebraically independent and \(K_U\) for tight \(U\) is algebraic over the field of its argument rows, both step bounds equal the row rank increment. If a component of size \(s>1\) first meets the support at a given step, every one of its vertices is a successor of a vertex in the new support, by strong connectivity. All \(s\) coordinate rows appear at that step, independent modulo the preceding row space. Thus \(s\le k\). Singletons already satisfy this. Closure under successors now forces the support into \(J_k\).

Conversely add the components of \(J_k\) one at a time, beginning with sinks and always taking a component whose strict successors have already been added. Each new coordinate space is tight and each increment is at most \(k\). This identifies \(R\) in Theorem~\ref{main}. The remaining coordinates are algebraically independent over \(K_R=\acl(\Q(x_i:i\in J_k))\), hence over \(\T\).
\end{proof}

\begin{corollary}
For every \(k\ge1\) the following inclusions are strict:
\[
 \T_k^\lin\subsetneq\T_{k+1}^\lin,\qquad
 \T_k^\alg\subsetneq\T_{k+1}^\alg .
\]
In fact \(\T_{k+1}^\lin\) contains infinitely many algebraically independent elements over \(\T_k^\alg\).
\end{corollary}
\begin{proof}
Use disjoint cycles of length \(k+1\), with distinct primes larger than \(k+1\) across all cycles. Every finite union satisfies the hypotheses of Theorem~\ref{examples}, so the full collection is independent by finite character.
\end{proof}

A two-cycle also shows why strongness was needed in Theorem~\ref{main}. For \(H=\Q x_1\) the field \(K_H\) contains \(x_2=e^{x_1}-p_1\), so \(\delta(H)=1\) and \(H\) contains no nonzero tight subspace. Yet \(K_H\subseteq\T_2^\lin\). Passing to the strong space spanned by both coordinates repairs the formula.

For an example of partial recovery take \(S_1=\{2\}\), \(S_2=\{1,3\}\), \(S_3=\{4\}\), \(S_4=\{5\}\), \(S_5=\{3\}\), \(S_6=\{6\}\), \(S_7=\{6\}\). Then
\[
 (d_1,\ldots,d_7)=(3,3,3,3,3,1,1).
\]
Even though the first component has just two vertices, a bound of two leaves its coordinates independent over the tower because of its dependence on the three-cycle.

\section{One algebraic parameter versus many linear parameters}
\begin{theorem}\label{separate}
For \(n\ge2\) let \(u_n>0\) be the unique solution of
\[
 \sum_{j=1}^n\exp(u_n^j)=n+1.
\]
Then \(u_n\in\T_1^\alg\cap\T_n^\lin\) and \(u_n\) is transcendental over \(\T_{n-1}^\lin\). In particular \(\T_1^\alg\) is contained in no fixed linear level.
\end{theorem}
\begin{proof}
The left side increases continuously from \(n\) to infinity on the nonnegative half-line. Put \(u=u_n\). If \(u\) were algebraic, SC on a rational basis of the span of the powers would make their basis exponentials algebraically independent. Clearing rational denominators by rescaling the basis would then turn the equation into a nonzero Laurent polynomial relation among independent elements. All exponent vectors are nonzero and coincident monomials have positive coefficients. Thus \(u\) is transcendental.

The powers now span an \(n\)-dimensional rational space \(D\). With \(Y_j=\exp(u^j)\), SC gives
\[
 n\le\td_\Q\Q(u,Y_1,\ldots,Y_n)\le 1+(n-1)=n.
\]
Hence \(D\) is tight, \(u,Y_1,\ldots,Y_{n-1}\) are algebraically independent, and \(a(D/0)=1,\ \ell(D/0)=n\).

No proper nonzero subspace of \(D\) is tight. Indeed, for an integral matrix \(M\) of row rank \(0<r<n\), each argument row evaluates to a nonconstant polynomial in \(u\), so the argument field has the same algebraic closure as \(\Q(u)\). Its \(r\) exponential monomials in \(Y\) are algebraically independent over \(\Q(u)\). To see this, the logarithmic differential rows in the ambient torus are the rows of \(M\) in the basis \(dY_i/Y_i\). Restriction to the hyperplane \(\sum Y_i=n+1\) kills just the span of the row \((Y_1,\ldots,Y_n)\). This row is outside the extended row space of \(M\), since no nonzero homogeneous rational linear form vanishes at the generic point of that affine hyperplane. Thus the restricted differentials have rank \(r\), proving the assertion in characteristic zero. The graph field thus has transcendence degree \(r+1\). The only possible nonzero first step inside \(D\) is \(D\) itself, and its linear label is \(n\). Apply Corollary~\ref{criterion}.
\end{proof}

\medskip
\begin{corollary}\label{joint}
For each \(k\ge1\), the family \((u_n)_{n>k}\) is algebraically independent over \(\T_k^\lin\).
\end{corollary}
\begin{proof}
Write \(D_n=\ang{u_n,u_n^2,\ldots,u_n^n}_{\Q}\). The interval from zero to \(D_n\) is a single step with label \((n,1)\). For a finite list of distinct indices greater than \(k\), add the spaces successively. Write \(N\) for the sum of the selected indices. Suppose the sum \(A\) already formed has a saturated flag with just the preceding labels, initially the empty flag. Then \(A\cap D_n\) is tight, hence zero or \(D_n\). In the latter case a saturated flag to \(A\) beginning with \(D_n\) would include \((n,1)\), contradicting Proposition~\ref{width}. Thus the sum is direct. The interval correspondence in that proof gives a single new step from \(A\) to \(A+D_n\) with label \((n,1)\).

Consequently the final sum is tight and has no nonzero reachable subspace for the linear bound \(k\). Otherwise a saturated flag through such a subspace would contain a label with linear entry at most \(k\). By Theorem~\ref{main} its graph field has transcendence degree \(N\) over the tower after taking the compositum. It is generated up to algebraic closure by \(u_n,e^{u_n},\ldots,e^{u_n^{n-1}}\) for the selected indices, since the last exponential in each block is determined by the sum equation. These \(N\) entries are therefore jointly independent. This proves the assertion for every finite subfamily.
\end{proof}

The two families of examples separate the roles of linear dimension and algebraic dimension. They also specify the scope of the lower bounds. For example, composing the maps \(t\mapsto e^t-p_i\) along a cycle gives an equation in one variable, whose nested exponential arguments need not be algebraic over that variable. These examples give no obstruction to solving an unrestricted nested equation in one unknown. For a different construction separating the unrestricted levels see \cite[Theorem 1]{Nested}.

\paragraph{Verification.}
The ancillary scripts \texttt{anc/checks.py} and \texttt{anc/crosscheck.py} test finite cases of the graph and projection arguments. The proofs above do not rely on those tests. The author directed the investigation. OpenAI ChatGPT assisted with the arguments, writing, literature review and computational checks.

\end{document}